\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{tikz}
\usepackage{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Four short answers on chip-firing, parking functions and brushing}, pdfauthor={Dylan Ireland}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\ZZ}{\mathbb Z}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\fas}{\operatorname{fas}}
\newcommand{\file}[1]{\texttt{#1}}

\title[Four short answers on chip-firing]{Four short answers on chip-firing, parking functions and brushing}
\author{Dylan Ireland}
\date{December 2026}

\begin{document}

\begin{abstract}
We answer four questions from papers on chip-firing and its relatives.
(1) The degree sequence of the parking functions of a hypergraph need not be log-concave. This answers a question of
Blanton, Dochtermann, Hong, Oh and Zhan. The example has four vertices and $13$ edges, and on four vertices fewer edges
do not suffice.
(2) The Tutte polynomial of a connected graph lies in the ideal generated by the Tutte polynomials of the graphs in which
a vertex $s$ is identified with a nonempty set of its neighbors and loops are removed. This was conjectured by Perrot and
Pham. We give explicit coefficients.
(3) The stable configurations of an equivalence class need not form a chain, contrary to a conjecture of Nguyen and Tran.
For Eulerian digraphs, and so for undirected graphs, we determine when they do.
(4) The brushing number of a regular tournament with $n$ vertices is at most $(n^2-4n+7)/4$, as conjectured by Howell,
Kavirathne and Pike. The bound is old: the brushing number of an Eulerian digraph is the least size of a feedback arc set,
and for these sets Reid proved it in 1969. For acyclic digraphs the brushing number is the width of a partial order on the
arcs.
\end{abstract}

\maketitle

\section{Introduction}

Chip-firing is a game on a graph. There are chips on the vertices, and a vertex with at least as many chips as edges that
leave it can fire, which means that it sends one chip along each of these edges. Parking functions, the Tutte polynomial and
the brushing of graphs are close to this game. We answer four questions from papers on these subjects. The
questions are independent of each other, and all answers are short. Table~\ref{tab:overview} gives an overview.

\begin{table}[ht]
\centering
\footnotesize
\begin{tabular}{@{}l@{\quad}l@{\quad}l@{\quad}l@{}}
\toprule
Section & Source & Question & Answer\\
\midrule
\ref{sec:hyper} & Blanton, Dochtermann, Hong, & Is the degree sequence of the parking & No. Four vertices and\\
 & Oh, Zhan \cite[Question 6.5]{BDHOZ} & functions of a hypergraph log-concave? & $13$ edges are enough.\\
\addlinespace
\ref{sec:tutte} & Perrot, Pham & Does $T_G$ lie in the ideal of the Tutte & Yes, with explicit\\
 & \cite[Conjecture 2]{PP} & polynomials of its contractions at $s$? & integer coefficients.\\
\addlinespace
\ref{sec:stable} & Nguyen, Tran & Do the stable configurations of a class & No. Criterion for\\
 & \cite[last conjecture]{NT} & form a chain? & Eulerian digraphs.\\
\addlinespace
\ref{sec:brush} & Howell, Kavirathne, Pike & Is the brushing number of a regular & Yes, by a theorem\\
 & \cite[Conjecture 5.1]{HKP} & tournament at most $(n^2-4n+7)/4$? & of Reid from 1969.\\
\addlinespace
\ref{sec:brush} & Kavirathne & Is the brushing number of an acyclic & Yes. The least number\\
 & \cite[Conjecture 3.0.19]{Kav} & digraph at most the number of paths & of such paths is the\\
 & & that decompose the poset of its arcs? & brushing number.\\
\bottomrule
\end{tabular}
\caption{The questions and the answers. The last question is a companion of the one before it.}
\label{tab:overview}
\end{table}

Every section can be read alone. It begins with the definitions and the question and contains a complete proof. Not every
part is new. The formula in Section~\ref{sec:tutte} is an inclusion-exclusion formula, and for $x=1$ it is a special case of a
proposition in \cite{PP}. The result on regular tournaments in Section~\ref{sec:brush} combines two known facts: a link between chips
and feedback arc sets, which goes back to Bj\"orner and Lov\'asz \cite{BL}, and the bound of Reid \cite{Reid}. Proposition~\ref{prop:width}
there is close to a lemma of Bryant and others \cite{BFGPP} on undirected graphs. On the way we
correct two statements in the sources, see Remarks~\ref{rem:sequence} and~\ref{rem:rotational}.

No proof uses a computer. Only the search in Remark~\ref{rem:small}(ii), the numbers in Table~\ref{tab:graphs} and some brushing
numbers in the last two sections do. These sections describe the programs and list open questions.

\section{Parking functions of hypergraphs}\label{sec:hyper}

\subsection{The question}
A hypergraph $H=(V,E)$ consists of a finite set $V$ of vertices and a set $E$ of subsets of $V$ with at least two elements,
the edges. We assume that $H$ is connected: any two vertices are joined by a sequence of edges in which consecutive edges
intersect. One vertex $q$ is the sink. The others are $1,\dots,n$. For a nonempty set $I\subseteq\{1,\dots,n\}$ and
$i\in I$ let $\deg_I(i)$ be the number of edges that contain $i$ and are not contained in $I$. A vector
$c=(c_1,\dots,c_n)$ of nonnegative integers is an \emph{$H$-parking function} if every nonempty set
$I\subseteq\{1,\dots,n\}$ contains an $i$ with $c_i<\deg_I(i)$. Its degree is $c_1+\dots+c_n$. The \emph{degree sequence} of
the $H$-parking functions is $a_0,a_1,\dots,a_d$, where $a_k$ is the number of $H$-parking functions of degree $k$, and $d$
is the largest degree.

Blanton, Dochtermann, Hong, Oh and Zhan introduced these notions in \cite{BDHOZ}. If all edges have two elements, then $H$
is a graph and we get the $G$-parking functions of a graph $G$. In this case the degree sequence is log-concave, that is,
$a_k^2\ge a_{k-1}a_{k+1}$ for $0<k<d$. This follows from results of Merino \cite{Merino} and Huh \cite{Huh}: the sequence is
the $h$-vector of a matroid. For hypergraphs the degree sequence is at least a pure $O$-sequence \cite[Section 3.1]{BDHOZ}. Question
6.5 of \cite{BDHOZ} reads:
\begin{quote}
\emph{Is the degree sequence of $H$-parking functions of a hypergraph log concave?}
\end{quote}
The answer is no.

\begin{theorem}\label{thm:hyper}
\begin{enumerate}
\item[(a)] Let $H$ have the vertices $q,1,2,3$ and the following $13$ edges, some of them repeated: $\{q,3\}$ four times,
$\{1,3\}$ three times, $\{2,3\}$ three times, $\{1,2,3\}$ twice, and $\{q,1,2,3\}$ once. The degree sequence of the
$H$-parking functions is
\[
  1,\ 3,\ 6,\ 10,\ 15,\ 21,\ 26,\ 29,\ 30,\ 29,\ 26,\ 21,\ 17,\ 11,\ 5 .
\]
It is not log-concave, because $a_{11}^2=21^2=441<442=26\cdot17=a_{10}a_{12}$.
\item[(b)] There is a hypergraph with $12$ vertices and $13$ edges, all of them different, with the same degree sequence.
\end{enumerate}
\end{theorem}

In \cite{BDHOZ} the edges form a set, so (b) is the answer to the question. In (a) every edge counts as often as it occurs.

\begin{proof}[Proof of (a)]
We have to look at seven sets $I$. The degrees are
\begin{gather*}
  \deg_{\{1\}}(1)=\deg_{\{2\}}(2)=6,\qquad \deg_{\{3\}}(3)=13,\qquad \deg_{\{1,2\}}(1)=\deg_{\{1,2\}}(2)=6,\\
  \deg_{\{1,3\}}(1)=\deg_{\{2,3\}}(2)=3,\qquad \deg_{\{1,3\}}(3)=\deg_{\{2,3\}}(3)=10,\\
  \deg_{\{1,2,3\}}(1)=\deg_{\{1,2,3\}}(2)=1,\qquad \deg_{\{1,2,3\}}(3)=5 .
\end{gather*}
So $c$ is an $H$-parking function if and only if $c_1\le5$, $c_2\le5$, $c_3\le12$ and
\[
  (c_1\le2\text{ or }c_3\le9),\qquad(c_2\le2\text{ or }c_3\le9),\qquad(c_1=0\text{ or }c_2=0\text{ or }c_3\le4).
\]
We sort by $c_3$. For $0\le c_3\le4$ all $36$ pairs $(c_1,c_2)$ with $0\le c_1,c_2\le5$ are allowed. For $5\le c_3\le9$ these
are the $11$ pairs with $c_1=0$ or $c_2=0$. For $10\le c_3\le12$ only the five pairs $(0,0)$, $(1,0)$, $(2,0)$, $(0,1)$, $(0,2)$
are left. With $[k]=1+t+\dots+t^{k-1}$ this gives
\[
  \sum_ka_kt^k=[5]\,[6]^2+t^5[5]\,(1+2t+2t^2+2t^3+2t^4+2t^5)+t^{10}[3]\,(1+2t+2t^2).
\]
Table~\ref{tab:hyper} contains the coefficients of the three summands and their sums.
\end{proof}

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}lrrrrrrrrrrrrrrr@{}}
\toprule
$k$ & 0 & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14\\
\midrule
$c_3\le4$ & 1 & 3 & 6 & 10 & 15 & 20 & 23 & 24 & 23 & 20 & 15 & 10 & 6 & 3 & 1\\
$5\le c_3\le9$ & & & & & & 1 & 3 & 5 & 7 & 9 & 10 & 8 & 6 & 4 & 2\\
$10\le c_3\le12$ & & & & & & & & & & & 1 & 3 & 5 & 4 & 2\\
\midrule
$a_k$ & 1 & 3 & 6 & 10 & 15 & 21 & 26 & 29 & 30 & 29 & 26 & 21 & 17 & 11 & 5\\
\bottomrule
\end{tabular}
\caption{The parking functions of the hypergraph in Theorem~\ref{thm:hyper}(a), counted by $k=c_1+c_2+c_3$.}
\label{tab:hyper}
\end{table}

Part (b) follows from the next lemma. If we apply it to all copies of an edge except one, then we need $3+2+2+1=8$ new
vertices for the hypergraph in (a).

\begin{lemma}\label{lem:separate}
Let $H$ be a connected hypergraph in which edges can occur several times. Choose some of the edges, where copies count as
different edges, and replace every chosen edge $e$ by $e\cup\{v_e\}$ with a new vertex $v_e$, a different one for every chosen
edge. Let $H'$ be the result. Then the $H'$-parking functions are the $H$-parking functions, extended by $0$ at all new
vertices. In particular, $H$ and $H'$ have the same degree sequence.
\end{lemma}

\begin{proof}
For an edge $e$ of $H$ let $e'$ be the corresponding edge of $H'$, so $e'=e\cup\{v_e\}$ or $e'=e$. We write $\deg'$ for
the degrees in $H'$. Every new vertex $v_e$ lies in only one edge, and this edge has other elements. So $\deg'_{\{v_e\}}(v_e)=1$,
and every $H'$-parking function is $0$ at $v_e$. From now on let $c$ be a vector that is $0$ at all new vertices.

Let $c$ be an $H$-parking function on the old vertices, and let $I$ be a nonempty set of vertices of $H'$ without $q$.
If $I$ contains a new vertex $v_e$ with $e\not\subseteq I$, then $\deg'_I(v_e)=1>0=c_{v_e}$. Otherwise $e\subseteq I$ for every
$v_e\in I$, and so the set $I_0$ of the old vertices in $I$ is not empty. There is an $i\in I_0$ with $c_i<\deg_{I_0}(i)$. If
$e$ contains $i$ and is not contained in $I_0$, then $e'$ is not contained in $I$. Hence $c_i<\deg_{I_0}(i)\le\deg'_I(i)$.

Conversely, let $c$ be an $H'$-parking function, and let $I_0$ be a nonempty set of old vertices without $q$. Let $I$ consist of
$I_0$ and all $v_e$ with $e\subseteq I_0$. For these new vertices $\deg'_I(v_e)=0$. So there is an $i\in I_0$ with
$c_i<\deg'_I(i)$. If $e'$ contains $i$ and is not contained in $I$, then $e$ is not contained in $I_0$. Hence
$c_i<\deg'_I(i)\le\deg_{I_0}(i)$.
\end{proof}

\begin{remark}\label{rem:small}
(i) Let $e$ be an edge that contains the sink. If we replace $e$ by the edges $\{q,i\}$ with $i\in e$, $i\ne q$, then no number
$\deg_I(i)$ changes, since $e$ is not contained in any of the sets $I$. So only the edges that avoid the sink make a
difference between graphs and hypergraphs. In particular, for a hypergraph with two or three vertices the parking functions are those of a
graph with parallel edges, and the degree sequence is log-concave. Thus four is the least number of vertices for an
example.

(ii) For four vertices we have made a complete search. The degree sequence is log-concave for all hypergraphs with
four vertices and at most $12$ edges, where every edge counts as often as it occurs. With $13$ edges there are only two
exceptions, up to the names of the vertices: the hypergraph in Theorem~\ref{thm:hyper}(a), and the one in which
$\{q,1,2,3\}$ and one copy of $\{q,3\}$ are replaced by $\{q,1,3\}$ and $\{q,2,3\}$. By (i) the two have the same parking
functions.

(iii) More copies of $\{q,3\}$ do not repair the example. If this edge occurs $4+j$ times, then the three ranges in the proof
become $0\le c_3\le4+j$, $5+j\le c_3\le9+j$ and $10+j\le c_3\le12+j$, and the last five terms of the sequence are
$26,21,17,11,5$ for every $j\ge0$. So log-concavity fails in the same way, and there are infinitely many examples on four vertices.
\end{remark}

\section{The Tutte polynomial and contractions at a vertex}\label{sec:tutte}

\subsection{The question}
In this section graphs are finite and undirected, and they may have loops and parallel edges. The Tutte polynomial
$T_G(x,y)$ is $1$ if $G$ has no edges. Otherwise it is determined by the rule that for every edge $e$
\[
  T_G=\begin{cases}
    y\,T_{G-e}&\text{if $e$ is a loop,}\\
    x\,T_{G/e}&\text{if $e$ is a bridge,}\\
    T_{G-e}+T_{G/e}&\text{in all other cases.}
  \end{cases}
\]
Here $G/e$ is the graph in which the ends of $e$ are identified and $e$ is removed. Other edges with the same ends become
loops.

Let $s$ be a vertex of a connected graph $G$. Let $N$ be the set of the neighbors of $s$, that is, of the vertices other than $s$ that
are joined to $s$ by an edge. For $W\subseteq N$ let $G_W$ be the graph that results from $G$ if $s$ and all vertices in $W$ are
identified and then all loops are removed. The new vertex is called $s$ again. In particular, $G_\emptyset$ is $G$
without its loops.

Perrot and Pham \cite{PP} extended the polynomial $T_G(1,y)$ to Eulerian digraphs, by means of the chip-firing game. As evidence that
there should also be such an extension in two variables they stated a conjecture on undirected graphs.

\begin{conjecture}[Perrot and Pham {\cite[Conjecture 2]{PP}}]\label{conj:PP}
In the ring $\QQ[x,y]$ the polynomial $T_G$ lies in the ideal generated by the polynomials $T_{G_W}$ with
$\emptyset\ne W\subseteq N$.
\end{conjecture}

If $s$ is the only vertex, then there are no generators. We exclude this case. The conjecture is true, and there is a
formula for the coefficients. For $v\in N$ let $d_v$ be the number of edges between $s$ and $v$. For $W\subseteq N$ let
$e(W)$ be the number of edges of $G$ with both ends in $W$, and let
\[
  [d]_W=\prod_{v\in W}(1+y+y^2+\dots+y^{d_v-1}),\qquad[d]_\emptyset=1 .
\]
A graph $G$ with $\ell$ loops satisfies $T_G=y^\ell\,T_{G_\emptyset}$, and all graphs $G_W$ stay the same if we remove the loops
of $G$. So it is enough to look at graphs without loops.

\begin{theorem}\label{thm:tutte}
Let $G$ be a connected graph without loops and with at least two vertices, and let $s$ be a vertex of $G$. Let $Z$ be the set
of the neighbors of $s$ in one component of $G-s$, and let $z\in Z$. Then
\begin{equation}\label{eq:tutte}
  T_G=\sum_{\emptyset\ne W\subseteq Z}(-1)^{|W|-1}\,y^{e(W)}\,P_W\,T_{G_W},
\end{equation}
where $P_W=[d]_W$ if $z\notin W$, and $P_W=[d]_W+(x-1)\,[d]_{W\setminus\{z\}}$ if $z\in W$.
\end{theorem}

\begin{corollary}\label{cor:PP}
Conjecture~\ref{conj:PP} is true for every connected graph with at least two vertices, even with $\ZZ[x,y]$ in place of
$\QQ[x,y]$.
\end{corollary}

For example, let $G$ be a triangle with the vertices $s,u,z$. Then $G_{\{u\}}$ and $G_{\{z\}}$ consist of two parallel edges and
have the Tutte polynomial $x+y$, and $G_{\{u,z\}}$ has no edges. The formula gives $T_G=(x+y)+x(x+y)-yx=x^2+x+y$.

\subsection{The proof}

\begin{lemma}\label{lem:parallel}
Let $A$ be a set of $d\ge1$ edges between two different vertices $u$ and $v$ of a graph $K$, and let $K'$ be the graph that
results from $K-A$ if $u$ and $v$ are identified. If $u$ and $v$ lie in the same component of $K-A$, then
$T_K=T_{K-A}+(1+y+\dots+y^{d-1})\,T_{K'}$. Otherwise $T_K=(x+y+y^2+\dots+y^{d-1})\,T_{K'}$.
\end{lemma}

\begin{proof}
We remove the edges of $A$ one after the other. If $j\ge2$ of them are left and $e$ is one of these, then $e$ is not a bridge, and
after the contraction of $e$ the other $j-1$ edges are loops. So the Tutte polynomial of the graph is $y^{j-1}\,T_{K'}$ plus the
Tutte polynomial of the graph without $e$. When only one edge $e$ is left, we have the graph $K-A+e$. Its Tutte polynomial is
$T_{K-A}+T_{K'}$ if $u$ and $v$ are connected in $K-A$, and $x\,T_{K'}$ if they are not, because then $e$ is a bridge.
\end{proof}

Now let $G$ and $s$ be as in Theorem~\ref{thm:tutte}. For disjoint sets $W,D\subseteq N$ let $G_{W,D}$ be the graph that
results from $G_W$ if for every $v\in D$ the $d_v$ edges of $G$ between $s$ and $v$ are removed. Edges of $G_W$ between
$s$ and $v$ that come from edges of $G$ between $W$ and $v$ are not removed.

\begin{lemma}\label{lem:star}
Let $W$ and $D$ be disjoint subsets of $N$ such that $G_{W,D}$ is connected. Then
\[
  T_{G_{W,D}}=\sum_{S\subseteq D}(-1)^{|S|}\,y^{e(W\cup S)-e(W)}\,[d]_S\,T_{G_{W\cup S}} .
\]
\end{lemma}

\begin{proof}
We use induction on $|D|$, for all $W$ at the same time. For $D=\emptyset$ there is nothing to show. Let $v\in D$ and
$D_0=D\setminus\{v\}$. The graph $G_{W,D_0}$ results from the connected graph $G_{W,D}$ if we add the $d_v$ edges of $G$ between $s$ and
$v$. We apply Lemma~\ref{lem:parallel} to $K=G_{W,D_0}$ and these edges. The graph $K'$ results from $G_{W,D}$ if $v$ is
identified with $s$. Its loops are the edges of $G$ between $v$ and $W$, and there are $e(W\cup\{v\})-e(W)$ of them. If we remove them,
we get $G_{W\cup\{v\},D_0}$, which is connected like $G_{W,D}$. Therefore
\[
  T_{G_{W,D}}=T_{G_{W,D_0}}-[d]_{\{v\}}\,y^{e(W\cup\{v\})-e(W)}\,T_{G_{W\cup\{v\},D_0}} .
\]
By induction, the first term is the part of the sum in the lemma with $v\notin S$. The second term, together with its sign, is the
part with $v\in S$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:tutte}]
Let $D=Z\setminus\{z\}$, and let $C$ be the component of $G-s$ that contains $Z$. In the graph $G_{\emptyset,D}$ the edges at $z$
still join $C$ to $s$, and the other components of $G-s$ are joined to $s$ as before. So this graph is connected, and
Lemma~\ref{lem:star} gives
\begin{equation}\label{eq:firststep}
  T_G=T_{G_{\emptyset,D}}+\sum_{\emptyset\ne S\subseteq D}(-1)^{|S|-1}\,y^{e(S)}\,[d]_S\,T_{G_S} .
\end{equation}
If we also remove the edges between $s$ and $z$, then $C$ is no longer connected to $s$. By Lemma~\ref{lem:parallel}
\[
  T_{G_{\emptyset,D}}=(x-1+[d]_{\{z\}})\,T_{G_{\{z\},D}} .
\]
The graph $G_{\{z\},D}$ is connected, too, and $e(\{z\})=0$. So we can apply Lemma~\ref{lem:star} again and get
\begin{equation}\label{eq:secondstep}
  T_{G_{\{z\},D}}=\sum_{S\subseteq D}(-1)^{|S|}\,y^{e(S\cup\{z\})}\,[d]_S\,T_{G_{S\cup\{z\}}} .
\end{equation}
The sum in \eqref{eq:firststep} is the part of \eqref{eq:tutte} with $z\notin W$. The product of $x-1+[d]_{\{z\}}$ and
\eqref{eq:secondstep} is the part with $z\in W$, where $W=S\cup\{z\}$.
\end{proof}

The coefficients in \eqref{eq:tutte} depend on the choice of $z$. There is also a symmetric formula, in which all neighbors of
$s$ occur.

\begin{corollary}\label{cor:symmetric}
Let $G$ and $s$ be as in Theorem~\ref{thm:tutte}, and let $c$ be the number of components of $G-s$. Then
\[
  \sum_{W\subseteq N}(-1)^{|W|}\,y^{e(W)}\,[d]_W\,T_{G_W}=(x-1)^c\,T_{G-s} .
\]
\end{corollary}

\begin{proof}
Let $c=1$. Then $Z=N$. In $G_{\{z\},N\setminus\{z\}}$ all edges of $G$ at $s$ are gone, so this graph is $G-s$ with the name $s$ for the
vertex $z$. By \eqref{eq:secondstep}, the part of \eqref{eq:tutte} with the factor $x-1$ is $(x-1)\,T_{G-s}$. This is
the claim, since $T_G=T_{G_\emptyset}$.

If $c>1$, then $G$ is the union of $c$ connected graphs $G^i$ that have only the vertex $s$ in common. The Tutte
polynomial of such a union is the product of the Tutte polynomials. Let $W\subseteq N$, and let $W_i$ be the set of the vertices of $W$ in
$G^i$. Then $G_W$ is the union of the graphs $G^i_{W_i}$, again with only $s$ in common, $e(W)=\sum_ie(W_i)$ and
$[d]_W=\prod_i[d]_{W_i}$. Hence the left side for $G$ is the product of the left sides for the graphs $G^i$. By the first
case it is $\prod_i(x-1)\,T_{G^i-s}=(x-1)^c\,T_{G-s}$.
\end{proof}

\begin{remark}\label{rem:tutte}
For $x=1$ the right side in Corollary~\ref{cor:symmetric} is $0$, and the formula expresses $T_G(1,y)$ by the polynomials $T_{G_W}(1,y)$ with
$W\ne\emptyset$. This is \cite[Proposition 9]{PP} in the case of undirected graphs. Perrot and Pham proved it for all Eulerian digraphs, by
counting recurrent configurations. Brugidou \cite[Theorem 1.1]{Brugidou} proved a formula in $x$ and $y$ for complete graphs in which
some vertices are identified. It is of the opposite kind: $s$ is deleted, and its neighbors are identified with each other.
\end{remark}

\section{The order on stable configurations}\label{sec:stable}

\subsection{The question}
Let $G$ be a finite digraph without loops. Parallel arcs are allowed, and $e(u,v)$ is the number of arcs from $u$ to $v$. Let $s$
be a global sink: no arc leaves $s$, and from every vertex there is a directed path to $s$. For $v\ne s$ let $d_v$ be the
number of arcs that leave $v$. The reduced Laplacian $\Delta$ is the matrix with a row and a column for every vertex except $s$ and with the
entries $\Delta_{vv}=d_v$ and $\Delta_{uv}=-e(u,v)$ for $u\ne v$. It is invertible \cite[Section 2]{NT}.

A configuration is a row vector $a$ with an integer $a_v$ for every vertex $v\ne s$, the number of chips at $v$. It is stable
if $0\le a_v<d_v$ for all $v$. If every vertex $v$ fires $\sigma_v$ times, then $a$ becomes $a-\sigma\Delta$. Two configurations $a$ and $b$ are
equivalent if $b-a=\sigma\Delta$ for an integer vector $\sigma$. This vector is unique, and we call it the script of the pair.
Undirected graphs with a chosen vertex $s$ are included: replace every edge by two opposite arcs and remove the
arcs that leave $s$.

Nguyen and Tran \cite{NT} call $a\Delta^{-1}$ the energy vector of $a$. They write $a\preceq b$ if no entry of
$b\Delta^{-1}-a\Delta^{-1}$ is negative. For equivalent configurations this means that no entry of the script is negative. They
proved that among the stable configurations of a class the critical one is the greatest and the superstable one
the least \cite[Theorem 8 and Corollary 11]{NT}. At the end of their paper they conjecture that the order \emph{is linear on the set
of all stable configurations of each equivalence class}. This is false, already for undirected graphs.

\begin{theorem}\label{thm:stable}
\begin{enumerate}
\item[(a)] Let $G$ be the path with the vertices $p,u,s,v,q$ in this order and with the sink $s$ in the middle. The configurations
$a=(0,0,1,0)$ and $b=(0,1,0,0)$ on $p,u,v,q$ are stable and equivalent, but neither $a\preceq b$ nor $b\preceq a$.
\item[(b)] Let $G$ be the cycle with the vertices $s,v_1,v_2,v_3,v_4,v_5$ in this order. The configurations $a=(0,0,0,1,1)$ and
$b=(1,1,0,0,0)$ on $v_1,\dots,v_5$ are stable and equivalent, but neither $a\preceq b$ nor $b\preceq a$.
\end{enumerate}
\end{theorem}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.95]
\draw (0,0) -- (4,0);
\fill (0,0) circle (2pt);
\fill (1,0) circle (2pt);
\draw[fill=white] (2,0) circle (3pt);
\fill (3,0) circle (2pt);
\fill (4,0) circle (2pt);
\node at (0,0.4) {$p$};
\node at (1,0.4) {$u$};
\node at (2,0.4) {$s$};
\node at (3,0.4) {$v$};
\node at (4,0.4) {$q$};
\node at (-1,-0.6) {$a$};
\node at (0,-0.6) {$0$};
\node at (1,-0.6) {$0$};
\node at (3,-0.6) {$1$};
\node at (4,-0.6) {$0$};
\node at (-1,-1.1) {$b$};
\node at (0,-1.1) {$0$};
\node at (1,-1.1) {$1$};
\node at (3,-1.1) {$0$};
\node at (4,-1.1) {$0$};
\node at (-1,-1.6) {$\sigma$};
\node at (0,-1.6) {$1$};
\node at (1,-1.6) {$1$};
\node at (3,-1.6) {$-1$};
\node at (4,-1.6) {$-1$};
\draw (7,0) -- (11,0);
\draw (7,0) -- (9,1.9) -- (11,0);
\fill (7,0) circle (2pt);
\fill (8,0) circle (2pt);
\fill (9,0) circle (2pt);
\fill (10,0) circle (2pt);
\fill (11,0) circle (2pt);
\draw[fill=white] (9,1.9) circle (3pt);
\node at (9,2.3) {$s$};
\node at (6.8,0.35) {$v_1$};
\node at (8,0.3) {$v_2$};
\node at (9,0.3) {$v_3$};
\node at (10,0.3) {$v_4$};
\node at (11.2,0.35) {$v_5$};
\node at (6,-0.6) {$a$};
\node at (7,-0.6) {$0$};
\node at (8,-0.6) {$0$};
\node at (9,-0.6) {$0$};
\node at (10,-0.6) {$1$};
\node at (11,-0.6) {$1$};
\node at (6,-1.1) {$b$};
\node at (7,-1.1) {$1$};
\node at (8,-1.1) {$1$};
\node at (9,-1.1) {$0$};
\node at (10,-1.1) {$0$};
\node at (11,-1.1) {$0$};
\node at (6,-1.6) {$\sigma$};
\node at (7,-1.6) {$1$};
\node at (8,-1.6) {$1$};
\node at (9,-1.6) {$0$};
\node at (10,-1.6) {$-1$};
\node at (11,-1.6) {$-1$};
\end{tikzpicture}
\caption{The two examples in Theorem~\ref{thm:stable}, with the scripts $\sigma$ of the pairs $a,b$.}
\label{fig:stable}
\end{figure}

\begin{proof}
In (a) the degrees $d_p,d_u,d_v,d_q$ are $1,2,2,1$, in (b) all degrees are $2$. So all four configurations are stable. Let
$\sigma$ be $(1,1,-1,-1)$ in (a) and $(1,1,0,-1,-1)$ in (b), see Figure~\ref{fig:stable}. For an undirected graph the entry of $\sigma\Delta$ at
a vertex $v$ is the sum of $\sigma_v-\sigma_w$ over all edges $vw$ at $v$, where $\sigma_s=0$. This gives
$\sigma\Delta=(0,1,-1,0)$ in (a) and $\sigma\Delta=(1,1,0,-1,-1)$ in (b), and this is $b-a$ in both cases. The script $\sigma$ has positive
and negative entries.
\end{proof}

In (a) the sink is a cut vertex, and the order is the product of the orders for the two sides. Example (b) has no cut vertex.

\begin{remark}\label{rem:sequence}
The conjecture was motivated by the sequence
\[
  a_*,\quad(a_*+\sigma^M\Delta)^\circ,\quad(a_*+2\sigma^M\Delta)^\circ,\quad\dots
\]
in \cite[(3)]{NT}. Here $a_*$ is superstable, the circle stands for stabilization, and $\sigma^M$ is a certain script with
positive entries. For undirected graphs $\sigma^M=(1,\dots,1)$. The sequence increases and ends with the critical configuration of the
class. Nguyen and Tran write that they know no example in which it leaves out a stable configuration of the class. In the path of
Theorem~\ref{thm:stable}(a) all four stable configurations are equivalent, but the sequence goes from $(0,0,0,0)$ at once
to $(0,1,1,0)$. In the example in \cite[Figure 4]{NT} the order is linear, but the sequence leaves out a configuration, too. There
$\sigma^M\Delta=(3,0,0,0)$, so $a_*=(1,0,0,1)$ is followed by $(4,0,0,1)$, which is stable, and the stable configuration
$(0,1,1,0)$ between these two does not occur.
\end{remark}

\subsection{A criterion for Eulerian digraphs}
Now let $G$ be a connected digraph without loops in which every vertex has as many incoming as outgoing arcs. Parallel arcs are
allowed. Let $s$ be any vertex. If we remove the arcs that leave $s$, then $s$ becomes a global sink, because a
connected Eulerian digraph is strongly connected. We call this the game on $G$ with the sink $s$. Connected undirected graphs are the special
case in which every edge is replaced by two opposite arcs.

For a set $X$ of vertices and a vertex $v$ let $\deg_X(v)$ be the number of arcs of $G$ that lead from vertices in $X$ to $v$. For
undirected graphs this is the number of edges between $v$ and $X$.

\begin{theorem}\label{thm:criterion}
Let $G$ be a connected Eulerian digraph without loops, and let $s$ be a vertex of $G$. In the game on $G$ with the sink $s$
there are two equivalent stable configurations that are not comparable if and only if there are disjoint nonempty sets $P$
and $N$ of vertices different from $s$ such that
\begin{enumerate}
\item[(1)] $\deg_P(v)>\deg_N(v)$ for all $v\in P$,
\item[(2)] $\deg_N(v)>\deg_P(v)$ for all $v\in N$,
\item[(3)] $\deg_P(v)<d_v$ and $\deg_N(v)<d_v$ for all other vertices $v\ne s$.
\end{enumerate}
\end{theorem}

\begin{proof}
For an integer vector $\sigma$ we put $\sigma_s=0$. Every vertex $v$ has $d_v$ incoming arcs in $G$. Hence for $v\ne s$
\begin{equation}\label{eq:entry}
  (\sigma\Delta)_v=\sigma_vd_v-\sum_{u\ne v}\sigma_u\,e(u,v)=\sum_{u\ne v}(\sigma_v-\sigma_u)\,e(u,v),
\end{equation}
where $u$ runs through all vertices of $G$, including $s$. If $a$ and $b$ are stable, then $|b_v-a_v|\le d_v-1$ for all $v$.
Conversely, an integer vector $x$ with $|x_v|\le d_v-1$ for all $v$ is the difference of its positive part and its negative
part, and both are stable. So there are two equivalent stable configurations that are not comparable if and only if there is
a $\sigma$ with positive and with negative entries such that $|(\sigma\Delta)_v|\le d_v-1$ for all $v\ne s$.

Let $P$ and $N$ be given. Let $\sigma$ be $1$ on $P$, $-1$ on $N$, and $0$ at all other vertices. For $v\in P$ equation \eqref{eq:entry}
gives $(\sigma\Delta)_v=d_v-\deg_P(v)+\deg_N(v)$. This number is not negative, and by (1) it is at most $d_v-1$. In the same way we get
$-(d_v-1)\le(\sigma\Delta)_v\le0$ for $v\in N$ from (2). For all other $v\ne s$ we have $(\sigma\Delta)_v=\deg_N(v)-\deg_P(v)$. Since
$\deg_P(v)+\deg_N(v)\le d_v$, the absolute value is at most $d_v$, and it is equal to $d_v$ only if $\deg_P(v)$ or $\deg_N(v)$ is $d_v$. This is
excluded by (3).

Now let $\sigma$ be given. Let $M>0$ be its largest and $m<0$ its smallest entry, and let $P$ and $N$ be the sets of the vertices with
$\sigma_v=M$ and with $\sigma_v=m$. They do not contain $s$. Let $v\in P$. In the last sum in \eqref{eq:entry} every arc from $N$ to $v$
contributes $M-m\ge2$, every arc from $P$ contributes $0$, and every other arc, also from $s$, at least $1$. Hence
\[
  d_v-1\ge(\sigma\Delta)_v\ge2\deg_N(v)+\bigl(d_v-\deg_P(v)-\deg_N(v)\bigr)=d_v+\deg_N(v)-\deg_P(v),
\]
which is (1). The proof of (2) is the same. Finally, let $v\ne s$ be in neither of the two sets. If all arcs that enter $v$ came from $P$,
then $(\sigma\Delta)_v=-(M-\sigma_v)d_v\le-d_v$, a contradiction. They cannot all come from $N$ for the same reason. This is (3).
\end{proof}

\begin{corollary}\label{cor:stable}
\begin{enumerate}
\item[(a)] If a digraph with a global sink has two equivalent stable configurations that are not comparable, then it has
at least five vertices.
\item[(b)] For complete graphs, with any vertex as the sink, the stable configurations of every class form a chain.
\item[(c)] Let $G$ be an undirected graph without parallel edges in which all degrees are at least $3$. Suppose that $G-s$ contains two edges
$v_1v_2$ and $w_1w_2$ without a common vertex and that no edge joins one of the $v_i$ to one of the $w_j$. Then there are equivalent stable
configurations that are not comparable.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) Let $b-a=\sigma\Delta$ with stable $a$ and $b$. Suppose that $v$ is the only vertex with $\sigma_v>0$. Then
$(\sigma\Delta)_v=\sigma_vd_v-\sum_{u\ne v}\sigma_u\,e(u,v)\ge d_v$, which is impossible. So if $\sigma$ has a positive entry,
then it has at least two. The same is true for negative entries. If $a$ and $b$ are not comparable, then $\sigma$ has at least
four entries.

(b) For $v\in P$ condition (1) says that $|P|-1>|N|$, and for $v\in N$ condition (2) says that $|N|-1>|P|$.

(c) Let $P=\{v_1,v_2\}$ and $N=\{w_1,w_2\}$. For $v\in P$ we have $\deg_P(v)=1$ and $\deg_N(v)=0$, and for $v\in N$ it is the other way
round. For all other $v$ the numbers $\deg_P(v)$ and $\deg_N(v)$ are at most $2$, and $d_v\ge3$.
\end{proof}

So the path in Theorem~\ref{thm:stable}(a) is an example with the least number of vertices. By (c) the conjecture fails for the cube and for
the Petersen graph, with any sink. It fails for almost all graphs: if each edge of a graph with $n$ vertices is
present with probability $1/2$, independently of the others, then for $n\to\infty$ the probability tends to $1$ that all degrees are at least $3$
and that there are two pairs of edges as in (c) which have no vertex in common, and one of these pairs avoids $s$.
Table~\ref{tab:graphs} contains the numbers for small graphs.

\begin{table}[ht]
\centering
\begin{tabular}{@{}lrrrrr@{}}
\toprule
number of vertices & 2 & 3 & 4 & 5 & 6\\
\midrule
connected simple graphs with a chosen sink & 1 & 3 & 11 & 58 & 407\\
graphs for which the conjecture fails & 0 & 0 & 0 & 3 & 72\\
\bottomrule
\end{tabular}
\caption{Failures of the conjecture. Two graphs with a sink count as one if there is an isomorphism that maps the sink to
the sink. The equivalent configurations were compared for all graphs, without the use of Theorem~\ref{thm:criterion}.}
\label{tab:graphs}
\end{table}

\section{Brushing}\label{sec:brush}

\subsection{The questions}
Let $G$ be a finite digraph without loops and parallel arcs. Howell, Kavirathne and Pike \cite{HKP} study the following
game. At the beginning there are brushes on the vertices. Then the vertices fire one after the other, each of them once.
A vertex $v$ can fire if the number of brushes at $v$ is at least the number of arcs that leave $v$. Then at least one brush moves along
every arc that leaves $v$, to the other end of the arc. The other brushes at $v$ move along these arcs, too, or stay at $v$. A
vertex without any arc can only fire if there is a brush on it. The \emph{brushing number} $B(G)$ is the least number of
brushes in a placement with which all vertices can fire in some order. Every vertex without any arc adds $1$ to $B(G)$. So we assume
from now on that $G$ has no such vertices.

A tournament is a digraph with exactly one arc between any two vertices. It is regular if all vertices have the same number
of outgoing arcs. Then it has an odd number $n=2m+1$ of vertices, and every vertex has $m$ outgoing and $m$ incoming arcs.
Conjecture 5.1 of \cite{HKP} is:
\begin{quote}
\emph{If $G$ is regular tournament, then $B(G)\le\frac{n^2-4n+7}4$.}
\end{quote}
The thesis of Kavirathne \cite{Kav}, on which \cite{HKP} is based, contains one more conjecture, on acyclic digraphs. Both are
true. We begin with a proposition that is used for both.

\subsection{Brushes and chains of arcs}
Let an order of the vertices of $G$ be given. We say that the arc $(v,w)$ continues the arc $(u,v)$ if $u$ comes before $v$
in this order. If each of the arcs $a_1,a_2,\dots,a_k$ except the first one continues the arc before it, then the tails of
these arcs come one after the other in the order. So there is a partial order on the set of arcs in which $a<b$ means that
such a sequence leads from $a$ to $b$. The width of a partial order is the largest number of elements of which no two are
comparable.

\begin{proposition}\label{prop:width}
The least number of brushes with which the vertices can fire in the given order is the width of this partial order on the
arcs. Hence $B(G)$ is the least width over all orders of the vertices.
\end{proposition}

\begin{proof}
Let the vertices fire in the given order. If a brush moves along $(u,v)$ and next along $(v,w)$, then $u$ has fired before
$v$. So the second arc continues the first one, and all arcs that are used by one brush are comparable. Since every arc is used, the
number of brushes is at least the width.

Conversely, let $r$ be the width. By Dilworth's theorem \cite{Dilworth} the set of arcs is the union of $r$ chains. Each chain is part
of a sequence of arcs in which every arc continues the one before it. We put one brush at the tail of the first arc of each of the
$r$ sequences, and let it move along its sequence. Consider a vertex $v$ when it is its turn to fire. Every arc $(v,w)$
that leaves $v$ is in one of the sequences. If it is the first arc there, the brush of this sequence has been at $v$ from the
beginning. Otherwise the arc before it is an arc $(u,v)$ such that $u$ comes before $v$. So $u$ has fired, and the brush has
arrived at $v$. A sequence contains at most one arc that leaves $v$, because the tails of its arcs are different. So the number
of brushes at $v$ is at least the number of arcs that leave $v$, and each of these arcs is used when the brushes move on.
\end{proof}

For undirected graphs, where several brushes may use one edge as well, Bryant, Franceti\'c, Gordinowicz, Pike and Pra{\l}at
\cite[Lemma~2.4]{BFGPP} proved that the brushing number is the least number of directed paths whose union is acyclic and covers all
edges. Proposition~\ref{prop:width} is the analogous statement for a digraph with a given order of the vertices, combined with
Dilworth's theorem.

\subsection{Eulerian digraphs and regular tournaments}
For a given order of the vertices we call an arc $(u,v)$ backward if $v$ comes before $u$, and forward otherwise. Let $\fas(G)$ be the least
number of backward arcs over all orders. This is the least size of a feedback arc set, that is, of a set of arcs whose removal
leaves an acyclic digraph.

\begin{corollary}\label{cor:fas}
We have $B(G)\ge\fas(G)$. If every vertex of $G$ has as many incoming as outgoing arcs, then $B(G)=\fas(G)$.
\end{corollary}

\begin{proof}
Let an order of the vertices be given. No arc continues a backward arc. So no two backward arcs are comparable, and the
width is at least the number of backward arcs. Now let every vertex have as many incoming as outgoing arcs. Then for every
vertex $v$ we can assign to the forward arcs that enter $v$ different arcs that leave $v$. The assigned arc continues the given one, and no arc
is assigned twice. This divides the set of all arcs into chains, and exactly the backward arcs are last in their
chains. So the width is at most the number of backward arcs.
\end{proof}

The corresponding fact for chip-firing is known: on an Eulerian digraph the least number of chips that allows an infinite game is
$\fas(G)$. Kiss and T\'othm\'er\'esz \cite[Theorem 3.19]{KT} proved this with ideas of Perrot and Pham \cite{PP2}, who treated recurrent
configurations. They report that it was already stated by Bj\"orner and Lov\'asz in a note added in proof in \cite{BL}, with
a proof of one inequality. Perrot and Pham also showed that it is NP-hard to compute $\fas(G)$ for Eulerian digraphs. By
Corollary~\ref{cor:fas} the same holds for the brushing number.

\begin{theorem}[Reid {\cite[Theorem 1]{Reid}}]\label{thm:reid}
Let $T$ be a tournament with $n\ge2$ vertices. If $n=2m$, then $\fas(T)\le(m-1)^2$. If $n=2m+1$, then
$\fas(T)\le m^2-m+1$.
\end{theorem}

Reid's formulation is that $T$ contains at least $\lfloor\frac n2\rfloor\lfloor\frac{n+3}2\rfloor-1$ arcs that do not contain a
directed cycle. For the convenience of the reader we give the short proof.

\begin{proof}
Let $f(n)$ be the largest value of $\fas(T)$ for tournaments with $n$ vertices. If we put a vertex $v$ first and the other
vertices in a best order behind it, then the backward arcs are the arcs that enter $v$ and at most $f(n-1)$ others. If we
put $v$ last, they are the arcs that leave $v$ and at most $f(n-1)$ others.

If $n=2m+1$, then the average number of outgoing arcs is $m$, so there is a vertex with at most $m$ outgoing arcs. Hence
\begin{equation}\label{eq:odd}
  f(2m+1)\le f(2m)+m .
\end{equation}
Let $n=2m$ with $m\ge2$. We show that
\begin{equation}\label{eq:even}
  f(2m)\le f(2m-2)+2m-3 .
\end{equation}
Suppose that $T$ has a vertex with at most $m-2$ incoming or at most $m-2$ outgoing arcs. Then we have
$\fas(T)\le f(2m-1)+m-2$, and this is at most $f(2m-2)+(m-1)+(m-2)$ by \eqref{eq:odd}. Otherwise every vertex has $m-1$ or $m$
outgoing arcs. Since the sum of these numbers is $m(2m-1)$, there are $m$ vertices of each kind. There is an arc
$(u,v)$ such that $u$ has $m-1$ and $v$ has $m$ outgoing arcs. Otherwise the $m$ vertices with $m$ outgoing arcs would send all these arcs to
the $m$ vertices of the other kind, and there would be no arcs between them, although $m\ge2$. We put $v$ first, $u$ last, and the other
vertices in a best order between them. The arcs that enter $v$ and the arcs that leave $u$ are backward. There are $m-1$ of each kind, and
$(u,v)$ is of both kinds. So $\fas(T)\le f(2m-2)+2m-3$.

We have $f(2)=0$. From \eqref{eq:even} we get $f(2m)\le1+3+\dots+(2m-3)=(m-1)^2$, and then \eqref{eq:odd} gives
$f(2m+1)\le(m-1)^2+m=m^2-m+1$.
\end{proof}

\begin{theorem}\label{thm:regular}
Let $T$ be a regular tournament with $n\ge3$ vertices. Then
\[
  \frac{n^2-1}8\le B(T)\le\frac{n^2-4n+7}4 .
\]
In particular, Conjecture 5.1 of \cite{HKP} is true.
\end{theorem}

\begin{proof}
Let $n=2m+1$. By Corollary~\ref{cor:fas} we have $B(T)=\fas(T)$, and $m^2-m+1=(n^2-4n+7)/4$. So the upper bound is
Theorem~\ref{thm:reid}. For the lower bound, let an order be given, and let $F$ be the set of the first $m$ vertices. There are
$m^2$ arcs that enter vertices in $F$, and $m(m-1)/2$ of them come from $F$ itself. The other $m(m+1)/2=(n^2-1)/8$ are
backward. For $n=1$, which we have excluded, one brush is needed, and the bound in the conjecture is $1$.
\end{proof}

The lower bound is a special case of a theorem of Huang, Ma, Shapira, Sudakov and Yuster \cite{HMSSY} on feedback arc sets of
Eulerian digraphs. The upper bound is not the best one for large $n$. For $n\ge8$ Reid improved the bound for $\fas(T)$ by $1$
\cite[Theorem 2]{Reid}. So $B(T)\le(n-1)(n-3)/4$ for regular tournaments with $n\ge9$ vertices, and equality in the conjecture
is possible only for $n\le7$. Jung \cite{Jung} proved a bound of the form $\frac{n^2}4-c\,n\log n$ with $c>0$, see
\cite[Section 3.1]{Bermond}. By theorems of Spencer \cite{Spencer1,Spencer2} and Fernandez de la Vega \cite{Vega} the largest
value of $\fas(T)$ for tournaments with $n$ vertices is $\frac{n^2}4-\Theta(n^{3/2})$.

\begin{remark}\label{rem:rotational}
A rotational tournament has an abelian group of odd order $n=2m+1$ as its vertex set. Its arcs are $(x,x+s)$ with $s\in S$,
where $S$ is a set that contains exactly one of the elements $x,-x$ for every $x\ne0$. Theorem 4.7 of \cite{HKP} says that
$B(T)=(n^2-1)/8$ for every rotational tournament. The proof there uses an order $v_1,\dots,v_n$ in which $v_k$ is entered by all
vertices before it if $k\le m$, and by $m$ vertices before it if $k>m$. For the cyclic group and $S=\{1,\dots,m\}$ the order
$0,1,\dots,n-1$ has this property, and the value is right. But such an order does not exist for every $S$.

Take the cyclic group of order $7$ and $S=\{1,2,4\}$. Here $B(T)=7$, not $6$. Modulo $7$ we have $-1=2+4$, $-2=1+4$ and
$-4=1+2$, and up to the order of the summands these are the only ways to write the elements of $-S$ as sums of two elements of $S$.
So every one of the $21$ arcs lies in exactly two cyclic triangles, and there are $21\cdot2/3=14$ of them. A feedback arc set
contains an arc of each cyclic triangle. So it has at least $7$ arcs, and by Theorem~\ref{thm:regular} we have $B(T)=7$. This
is also a case of equality in the conjecture. In general, the number in \cite[Theorem 4.7]{HKP} is only a lower bound.
\end{remark}

\subsection{Acyclic digraphs}

\begin{theorem}\label{thm:acyclic}
Let $G$ be an acyclic digraph in which every vertex has an arc. Then $B(G)$ is the largest number of arcs of which no two lie on a common
directed path.
\end{theorem}

\begin{proof}
For any order of the vertices, comparable arcs lie on a common directed path. So by Proposition~\ref{prop:width} the number in
the theorem is at most $B(G)$. Since $G$ is acyclic, there is an order without backward arcs. For this order $(v,w)$ continues
$(u,v)$ whenever both are arcs of $G$. So two arcs are comparable if and only if they lie on a common directed path, and the
width is the number in the theorem.
\end{proof}

In the language of paths this is a classical fact, a case of Dilworth's theorem: in an acyclic digraph the least number of directed paths
that cover all arcs is the largest number of arcs of which no two lie on a common directed path.

This settles Conjecture 3.0.19 of the thesis \cite{Kav}. There the arcs of $G$ are considered as a poset, in which $a$ is below
$b$ if the head of $a$ is the tail of $b$. For this one has to take the transitive closure and to assume that $G$ is acyclic. Then
$a$ is below $b$ if some directed path begins with $a$ and ends with $b$. Kavirathne proved that $B(G)$ is at least the width of
this poset \cite[Theorem 3.0.20]{Kav} and conjectured that $B(G)$ is at most the number of paths in a minimum path
decomposition of its comparability digraph. Every such path is a chain. So if every arc of $G$ lies on one of the paths, then
their number is at least the width, which is $B(G)$ by Theorem~\ref{thm:acyclic}, and the conjecture is true. An arc that is not
comparable to any other arc has to be counted as a path here. Otherwise the conjecture would fail for a digraph with only one
arc.

Theorem~\ref{thm:acyclic} also gives short proofs of three results in \cite{HKP}. If all arcs of $G$ are reversed, then $B(G)$ does
not change \cite[Theorem 4.5]{HKP}. If $G$ has $n$ vertices, then $B(G)\le\lfloor n^2/4\rfloor$ \cite[Theorem 3.9]{HKP}: if no
two arcs of a set lie on a common directed path, then no vertex is the head of one of them and the tail of another one, so the set
has at most $h(n-h)$ arcs, where $h$ is the number of heads. Equality holds for transitive tournaments
\cite[Theorem 3.3]{HKP}: take all arcs from the first $\lfloor n/2\rfloor$ vertices to the others.

\section{Programs}\label{sec:programs}

There is one program for each of the four sections: \file{hypergraph.py}, \file{tutte.py}, \file{stable.py} and
\file{brushing.py}. The program \file{verify.py} runs all four. The program \file{second\_check.py} checks the same statements in other
ways and shares no code with them. All are written in Python, need no other packages, calculate without rounding, and take less
than a minute together.

For Section~\ref{sec:hyper} the parking functions of both hypergraphs in Theorem~\ref{thm:hyper} are counted straight from the
definition. For Remark~\ref{rem:small}(ii) both programs went through all hypergraphs with four vertices and at most $13$ edges,
where hypergraphs with the same numbers $\deg_I(i)$ and most of those that differ only by the names of the vertices were identified.
These are $74438$ cases.

For Section~\ref{sec:tutte} both formulas are tested for all connected graphs with up to five vertices and few parallel edges, and for
random graphs with six vertices. The eight Tutte polynomials in \cite[Figure 12]{PP} (arXiv version) are computed again.

For Section~\ref{sec:stable} the numbers in Table~\ref{tab:graphs} were found from the definition of the order. They agree with
Theorem~\ref{thm:criterion}, which was also tested for random Eulerian digraphs.

For Section~\ref{sec:brush} the brushing numbers of all Eulerian digraphs with at most four vertices, of many acyclic digraphs with at
most five vertices, and of the regular tournaments with at most seven vertices were found by a complete search in the game. Up to
isomorphism there are three regular tournaments with seven vertices. Their brushing numbers are $6$, $7$ and $7$.

\section{Open questions}\label{sec:open}

\begin{enumerate}
\item[(1)] Is the degree sequence of the parking functions of a hypergraph always unimodal? In our search we found no
exception. How small can $a_k^2/(a_{k-1}a_{k+1})$ be? In our examples this number is $441/442$.
\item[(2)] Is there a polynomial in two variables for Eulerian digraphs that satisfies a formula like Corollary~\ref{cor:symmetric}
and gives the polynomial of Perrot and Pham for $x=1$? They stated Conjecture~\ref{conj:PP} as evidence for such a polynomial.
\item[(3)] For which digraphs with a global sink do the stable configurations of every class form a chain?
Theorem~\ref{thm:criterion} answers this only for Eulerian digraphs. How hard is it to decide whether there are sets $P$ and $N$ as in this
theorem?
\item[(4)] What is the largest brushing number of a regular tournament with $n$ vertices? For $n=3,5,7,9,11$ it is
$1,3,7,12,20$. The bound $(n-1)(n-3)/4$ is attained for $n=9$ by three cyclic triangles that are joined like a cyclic triangle
\cite[Section 3]{Reid}, and for $n=11$, according to our program, by the arcs $(x,x+s)$ modulo $11$ with $s\in\{1,3,4,5,9\}$.
\end{enumerate}

\subsection*{Acknowledgments}
The proofs, the programs and the text were made with generative AI tools under the author's direction. The author takes
full responsibility for the contents.


\begin{thebibliography}{99}
\raggedright

\bibitem{Bermond}
J.-C. Bermond, Ordres \`a distance minimum d'un tournoi et graphes partiels sans circuits maximaux, \emph{Math. Sci.
Humaines} \textbf{37} (1972), 5-25. \url{https://www.numdam.org/item/MSH_1972__37__5_0/}.

\bibitem{BL}
A. Bj\"orner and L. Lov\'asz, Chip-firing games on directed graphs, \emph{J. Algebraic Combin.} \textbf{1} (1992), 305-328.
\href{https://doi.org/10.1023/A:1022467132614}{doi:10.1023/A:1022467132614}.

\bibitem{BDHOZ}
T. Blanton, A. Dochtermann, I. Hong, S. Oh, and J. Zhan, Parking functions and chip-firing on hypergraphs, \emph{Comb.
Theory} \textbf{6}(4) (2026), \#6. \url{https://escholarship.org/uc/item/4904300w},
\href{https://arxiv.org/abs/2508.09720}{arXiv:2508.09720}.

\bibitem{Brugidou}
V. Brugidou, A recurrence for certain Tutte polynomials, preprint, version 2, 2025.
\href{https://arxiv.org/abs/2509.20959v2}{arXiv:2509.20959v2}.

\bibitem{BFGPP}
D. Bryant, N. Franceti\'c, P. Gordinowicz, D. A. Pike, and P. Pra{\l}at, Brushing without capacity restrictions, \emph{Discrete Appl.
Math.} \textbf{170} (2014), 33-45. \href{https://doi.org/10.1016/j.dam.2014.01.024}{doi:10.1016/j.dam.2014.01.024}. The number of the lemma
is that of the copy on the home page of P. Pra{\l}at.

\bibitem{Dilworth}
R. P. Dilworth, A decomposition theorem for partially ordered sets, \emph{Ann. of Math.} (2) \textbf{51} (1950), 161-166.
\href{https://doi.org/10.2307/1969503}{doi:10.2307/1969503}.

\bibitem{Vega}
W. Fernandez de la Vega, On the maximum cardinality of a consistent set of arcs in a random tournament, \emph{J. Combin. Theory
Ser. B} \textbf{35} (1983), 328-332. \href{https://doi.org/10.1016/0095-8956(83)90060-6}{doi:10.1016/0095-8956(83)90060-6}.

\bibitem{HKP}
J. Howell, S. D. Kavirathne, and D. A. Pike, Brushing directed graphs, preprint, 2024.
\href{https://arxiv.org/abs/2410.04559}{arXiv:2410.04559}.

\bibitem{HMSSY}
H. Huang, J. Ma, A. Shapira, B. Sudakov, and R. Yuster, Large feedback arc sets, high minimum degree subgraphs, and long
cycles in Eulerian digraphs, \emph{Combin. Probab. Comput.} \textbf{22} (2013), 859-873.
\href{https://arxiv.org/abs/1202.2602}{arXiv:1202.2602}.

\bibitem{Huh}
J. Huh, $h$-vectors of matroids and logarithmic concavity, \emph{Adv. Math.} \textbf{270} (2015), 49-59.
\href{https://arxiv.org/abs/1201.2915}{arXiv:1201.2915}.

\bibitem{Jung}
H. A. Jung, On subgraphs without cycles in a tournament, in: \emph{Combinatorial Theory and its Applications, II
(Balatonf\"ured, 1969)}, North-Holland, Amsterdam, 1970, 675-677.

\bibitem{Kav}
S. D. Kavirathne, \emph{Brushing directed graphs}, M.Sc. thesis, Memorial University of Newfoundland, 2024.
\href{https://doi.org/10.48336/69ca-0940}{doi:10.48336/69ca-0940}.

\bibitem{KT}
V. Kiss and L. T\'othm\'er\'esz, Chip-firing games on Eulerian digraphs and NP-hardness of computing the rank of a divisor on
a graph, \emph{Discrete Appl. Math.} \textbf{193} (2015), 48-56. \href{https://arxiv.org/abs/1407.6958}{arXiv:1407.6958}.

\bibitem{Merino}
C. Merino, The chip firing game and matroid complexes, in: \emph{Discrete Models: Combinatorics, Computation, and Geometry
(Paris, 2001)}, Discrete Math. Theor. Comput. Sci. Proc. AA, 2001, 245-256.

\bibitem{NT}
H. T. Nguyen and T. T. H. Tran, A maximizing characteristic for critical configurations of chip-firing games on digraphs,
\emph{Discrete Appl. Math.} \textbf{250} (2018), 38-46. \href{https://arxiv.org/abs/1711.10805}{arXiv:1711.10805}.

\bibitem{PP2}
K. Perrot and T. V. Pham, Feedback arc set problem and NP-hardness of minimum recurrent configuration problem of chip-firing game
on directed graphs, \emph{Ann. Comb.} \textbf{19} (2015), 373-396. \href{https://arxiv.org/abs/1303.3708}{arXiv:1303.3708}.

\bibitem{PP}
K. Perrot and T. V. Pham, Chip-firing game and a partial Tutte polynomial for Eulerian digraphs, \emph{Electron. J. Combin.}
\textbf{23}(1) (2016), \#P1.57. \href{https://arxiv.org/abs/1306.0294}{arXiv:1306.0294}.

\bibitem{Reid}
K. B. Reid, On sets of arcs containing no cycles in a tournament, \emph{Canad. Math. Bull.} \textbf{12} (1969), 261-264.
\href{https://doi.org/10.4153/CMB-1969-032-x}{doi:10.4153/CMB-1969-032-x}.

\bibitem{Spencer1}
J. Spencer, Optimal ranking of tournaments, \emph{Networks} \textbf{1} (1971), 135-138.
\href{https://doi.org/10.1002/net.3230010204}{doi:10.1002/net.3230010204}.

\bibitem{Spencer2}
J. Spencer, Optimally ranking unrankable tournaments, \emph{Period. Math. Hungar.} \textbf{11} (1980), 131-144.
\href{https://doi.org/10.1007/BF02017965}{doi:10.1007/BF02017965}.

\end{thebibliography}
\end{document}